\documentclass[11pt]{article}
\usepackage[margin=1.08in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}

\title{Phase sensitivity of the strip width\\of a repeated integer walk}
\author{Contributed by Jaden Wong}
\date{8 December 2026}
\begin{document}
\maketitle
\begin{abstract}
A finite word of integer increments can be read periodically, starting at any cut. How much does that choice change the capacity needed to execute a fixed number of periods? We show that the difference between any two minimum capacities is at most the absolute drift of one period, independently of the number of periods. A three-step family attains the bound. An exact formula identifies how much of the drift moves each extremum at a given cut. The argument gives a linear-time computation of the best starting phase.
\end{abstract}

\section{Capacity and the phase bound}
Let $w=(a_1,\ldots,a_m)$ be a word of integers. Its positions are $s_0=0$ and $s_i=\sum_{j=1}^i a_j$ for $1\le i\le m$. Write $d(w)=s_m$ for its drift and $L(w),H(w)$ for its least and greatest positions. The walk can start with any integer balance $x$. A strip of capacity $C$ admits that balance exactly when $0\le x+s_i\le C$ for every $i$. Thus the set of feasible balances is
\[
 [-L(w),\,C-H(w)]\cap\Z.
\]
The least feasible capacity is the width $W(w)=H(w)-L(w)$. At this capacity the starting balance is forced to be $-L(w)$.

For an integer $r\ge1$, let $w^r$ be the word formed from $r$ consecutive copies of $w$, carrying the balance over between copies. A cut $w=uv$ starts a period at the first step of $v$ and changes the period word to $vu$.

\begin{theorem}\label{thm:main}
For every cut $w=uv$ and every $r\ge1$,
\[
  W(w^r)=W(w)+(r-1)|d(w)|,\qquad
  |W((vu)^r)-W((uv)^r)|\le |d(w)|.
\]
For each positive integer $h$ there is a word of drift $h$ and a cut attaining equality for every $r$.
\end{theorem}

The interval and endpoint of a unit-step word are the classical rank-one Munn-tree coordinates. Brough gives their multiplication explicitly \cite[Sec.~3]{brough}. An integer jump may be expanded into unit steps of the same sign without changing either extremum. This note uses those coordinates to compare the widths of two readings of the same periodic word.

\section{What changes at the cut}
The positions in the $(j+1)$st copy of $w$ are the positions of $w$ translated by $j d(w)$. Taking the largest and smallest translates over $0\le j<r$ gives
\begin{align*}
 L(w^r)&=L(w)+\min\{0,(r-1)d(w)\},\\
 H(w^r)&=H(w)+\max\{0,(r-1)d(w)\}.
\end{align*}
Subtraction proves the first assertion of Theorem~\ref{thm:main}. Both phases have the same drift, so their signed width difference is already determined by one period.

Suppose the cut follows step $k$. In the original coordinates put
\[
 A=\{s_0,\ldots,s_k\},\qquad B=\{s_k,\ldots,s_m\},\qquad d=s_m.
\]
Before the cut the position set is $A\cup B$. After it the set is
$\big(B\cup(A+d)\big)-s_k$, since the initial block of steps is now traversed after the old terminal position. Translation by $-s_k$ preserves width. If $d\ge0$, shifting $A$ raises each extremum of the union by an amount in $[0,d]$. The width change is the difference of these two amounts, so it lies in $[-d,d]$. Negating all increments covers $d<0$. Any two phases are related by a cut, so this also bounds the full spread of capacities.

For sharpness take $w=(h,h,-h)$ and cut after its first step. Its positions are $0,h,2h,h$, whereas those of the rotation are $0,h,0,h$. The widths are $2h$ and $h$. Both words gain $(r-1)h$ in width on repetition. This proves Theorem~\ref{thm:main}.

\begin{corollary}\label{cor:gain}
Let $d\ge0$. Write $A_-,A_+$ and $B_-,B_+$ for the extrema of the two sets above and $z_+=\max(0,z)$. The signed change $W(vu)-W(uv)$ equals
\[
  \big(d-(B_+-A_+)_+\big)_+ -
  \min\{d,(B_--A_-)_+\}.
\]
If $d>0$, the cut increases the width by the full drift precisely when $A_+\ge B_+$ and $B_-\le A_-$.
\end{corollary}
\begin{proof}
The maximum moves by $\max(A_++d,B_+)-\max(A_+,B_+)$. The gap from $A_+$ to the old maximum consumes the first $(B_+-A_+)_+$ units of translation, giving the first term. The minimum moves only while $A_-+d$ is below $B_-$, giving the second term. For their difference to equal $d$, the maximum must rise by $d$ and the minimum must stay fixed.
\end{proof}

\newpage
\section{Choosing a starting phase}
For each $k$ one needs four numbers, the extrema of the prefix and suffix of the position sequence. Prefix extrema follow from a forward scan and suffix extrema from a backward scan. At a cut, take
\[
  \max(B_+,A_++d)-\min(B_-,A_-+d).
\]
This expression works with either sign of $d$. Minimizing it over $0\le k<m$ gives the best phase for every positive number of laps. The scans and minimization take $O(m)$ integer comparisons and additions and use $O(m)$ stored integers. The empty word has width zero.

For $w=(4,-5,2,1)$ the drift is $2$. The table lists one-period extrema in each phase's own coordinates. It also shows how a cut can preserve the required capacity while changing the initial balance at which it is attained.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
Cut after $k$ & $L$ & $H$ & $W$ & $W$ for three laps\\
\midrule
0 & $-1$ & 4 & 5 & 9\\
1 & $-5$ & 2 & 7 & 11\\
2 & 0 & 7 & 7 & 11\\
3 & 0 & 5 & 5 & 9\\
\bottomrule
\end{tabular}
\end{center}
At cuts $0$ and $3$ the least three-lap capacity is $9$. The initial balances are respectively $1$ and $0$.

\paragraph{Formal verification and preparation.}
The companion Lean 4.19.0 file \texttt{PhaseWidth.lean} proves the capacity criterion, the repetition formula, the phase bound, the exact change at a cut, and the sharpness family. It uses integer lists and imports \texttt{Std}. The paper and the formalization were generated by OpenAI Codex.

\end{document}